\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Which partial separability classes exist?},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\theoremstyle{definition}

\newtheorem{example}[lemma]{Example}
\newcommand{\CC}{\mathbb C}

\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\proj}[1]{\lvert #1\rangle\langle #1\rvert}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[Which partial separability classes exist?]{Which partial separability classes exist?}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\email{jon@coracle.us}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint. OpenAI Codex contributed substantially to the mathematical exploration, proof development, Lean formalization, computational checks and writing.}
\date{December 12, 2026}
\begin{document}

\newcommand{\Pos}{\mathcal P}
\newcommand{\Lat}{\mathcal L}
\newcommand{\cl}{\mathcal C}
\newcommand{\Spt}{\mathcal S}
\newcommand{\prof}{\mathcal U}
\newcommand{\Max}{\operatorname{Max}}
\newcommand{\Min}{\operatorname{Min}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Down}{\mathord\downarrow}
\newcommand{\Up}{\mathord\uparrow}
\newcommand{\eqp}{\operatorname{eq}}
\newcommand{\trn}{\operatorname{tr}}
\newcommand{\sgn}{\operatorname{sgn}}

\begin{abstract}
Szalay asked whether every label allowed by the partial
separability order is realized by a state. In fixed local dimensions
there is an obstruction. On seventeen qubits the label
requiring all seven-block partitions in a minimal mixture
is empty. There are $25\,708\,104\,786$ such partitions,
whereas at most $4^{17}=17\,179\,869\,184$ terms suffice.
If the local dimensions can grow, every label is realizable.
A coherent sum over constant words together with a prescribed
diagonal gives a state separating any partition ideal from
all partitions outside it. Local classical registers combine
the resulting states. This gives simultaneous rational
representatives of all classes, with nonempty interiors,
such that deterministic local operations with classical
communication realize exactly the label order on these
representatives. We also bound the dimension needed for
universality on a logarithmic scale.
\end{abstract}
\maketitle

\section{Two different dimension questions}

A mixed state can have a separate product decomposition for
each of several partitions. It can also have a decomposition
whose terms use different partitions. The latter freedom leads
to the partial separability hierarchy of Szalay and
K\"ok\'enyesi \cite{SK} and Szalay \cite{Thesis,S}. Its labels record
all the families of partitions that can be used in a mixture.
We ask which labels actually occur.

Let $\Pos_n$ be the partitions of $[n]=\{1,\ldots,n\}$,
$n\ge2$, ordered by refinement. Thus $\pi\le\tau$ means each
block of $\pi$ is contained in a block of $\tau$. Let
$\Lat_n$ be the nonempty down-sets of this poset, ordered
by inclusion. We use the word ideal for a down-set here,
without imposing closure under joins. For example,
$\Down\pi=\{\sigma:\sigma\le\pi\}$. Each party has
Hilbert space $\CC^{d_i}$ with $2\le d_i<\infty$.
Write $D=\prod_i d_i$. For $L\in\Lat_n$, define
\begin{equation}\label{eq:sets}
 \Spt(L)=\conv\{\proj{x}:\norm x=1,\quad
          x=\bigotimes_{B\in\pi}x_B\text{ for some }\pi\in L\}.
\end{equation}
Each $\Spt(L)$ is compact. Put
\[
       \prof(\rho)=\{L\in\Lat_n:\rho\in\Spt(L)\}.
\]
This is a nonempty up-set, since the largest ideal contains
the one-block partition. A label is any nonempty up-set $U$
of $\Lat_n$. Its class is
$\cl_U=\{\rho:\prof(\rho)=U\}$. In particular, the label
$\Up T=\{L:T\subseteq L\}$ prescribes $T$ as the unique
minimal ideal sufficient for forming the state.

In \cite[Sec.~III.A]{S} the local spaces are fixed with
finite dimensions greater than one. Conjecture~1 of
\cite[p.~11]{S} asserts nonemptiness for every label in
the full classification. Conjecture~2 concerns conversion
by local operations and classical communication (LOCC).
We distinguish the fixed-space assertion from existence in
some finite dimensions, and distinguish conversion of
representatives from conversion of every member of a class.

\begin{theorem}\label{th:neg}
For every $T\in\Min\prof(\rho)$ one has
\[
                        |\Max T|\le(\rank \rho)^2\le D^2 .
\]
For $n=17$ qubits let $T$ consist of the partitions with
at least seven blocks. Then $\cl_{\Up T}$ is empty.
In particular the universal fixed-space assertions of
Conjectures~1 and~2 in \cite{S} fail.
\end{theorem}

\begin{theorem}\label{th:pos}
Let $U$ be a label. If $r=|\Max(\Lat_n\setminus U)|>0$,
put
\[
 q=\max\{|\pi|:\pi\in\Max H,\quad H\in\Max(\Lat_n\setminus U)\},
\]
where $|\pi|$ counts blocks. Then $2\le q\le n$ and the
class exists whenever
\begin{equation}\label{eq:space}
                     \prod_i\lfloor d_i/q\rfloor\ge r.
\end{equation}
For $r=0$ the class exists in every dimension.
Every nonempty class in any fixed dimensions contains
an open ball in the trace-one Hermitian space. The ball
can be centered at a positive definite rational matrix
over $\mathbb Q(i)$.
\end{theorem}

\begin{theorem}\label{th:joint}
In one common choice of finite dimensions there are real
rational positive definite states $\rho_U\in\operatorname{int}
\cl_U$ and deterministic LOCC channels $\Phi_V$ for all
labels, satisfying
\[
 \Phi_V(\rho_U)=\rho_{U\cup V},\qquad
 \Phi_V\Phi_W=\Phi_{V\cup W}.
\]
In particular, an LOCC conversion from $\rho_U$ to
$\rho_V$ is possible exactly when $U\subseteq V$. This
proves the weak class conversion rule in sufficiently
large dimensions.
\end{theorem}

Write $K_n=|\Lat_n|$. Let $D_n$ be the smallest total
dimension of a single choice of local spaces realizing
all labels. Write $D_n^{=}$ if the local dimensions must
be equal and $D_n^{\rm joint}$ if we require the simultaneous
conclusion of Theorem~\ref{th:joint}.

\begin{theorem}\label{th:size}
With dimension denoting total dimension we have
\[
    K_n^{\,1/5-o(1)}\le D_n\le D_n^{=}\le K_n^{\,1+o(1)},
    \qquad D_n^{=}\ge K_n^{\,1/4-o(1)}.
\]
For the simultaneous channels there is a sharper bound
\[
       \frac{K_n+1}{2}\le D_n^{\rm joint}
       \le \big(n\lceil(K_n-1)^{1/n}\rceil\big)^n
       = K_n^{\,1+o(1)} .
\]
\end{theorem}

Equivalently, the number of qubits of total Hilbert-space
capacity required is of order $\log_2 K_n$. This
interpretation counts dimension. It keeps the original
$n$ parties fixed.

\section{A forbidden label on seventeen qubits}

\begin{proof}[Proof of Theorem~\ref{th:neg}]
Take a decomposition witnessing $\rho\in\Spt(T)$.
Every term with positive weight is supported in the
range of $\rho$, by testing on its kernel. If $\rho$
has rank $h$, trace-one Hermitian matrices on the
range form an affine space of real dimension $h^2-1$.
By Carath\'eodory's theorem choose at most $h^2$
terms of this same kind. Explicitly, while there are
more terms one takes a nonzero real linear dependence
of their projectors. Its coefficients sum to zero by
trace. Subtract a multiple of these coefficients from
the weights until one weight reaches zero and remove
the term.

Each remaining term can be assigned to a maximal
partition of $T$ above its original partition. The
ideal generated by these choices is contained in $T$
and suffices for the mixture. Minimality makes it $T$,
so every maximal element must have been chosen.
For the specified $T$, the maximal elements are all
partitions into seven blocks. Their number follows from
\[
 S(j,k)=S(j-1,k-1)+k S(j-1,k),\qquad S(0,k)=[k=0]
\]
with out-of-range entries zero, by adding the last
element. We find $S(17,7)=25\,708\,104\,786>4^{17}$.
The label $\Up T$ obeys the up-set condition and
contains the largest ideal, proving the first failure.

To see the second failure, take the source label
$\{\Pos_{17}\}$, realized by the pure state proportional
to $\ket{0}^{\otimes17}+\ket{1}^{\otimes17}$ at the
vector level. Every nontrivial cut has Schmidt rank two
and a pure state only decomposes on its own ray.
The source label is contained in the missing target
label. No map can send the source into an empty class.
This uses the quantifier over \emph{all} labels in
\cite[Conjecture~2]{S}. It leaves open the strong
conversion question restricted to nonempty classes.
\end{proof}

Seventeen is the first party count at which a uniform
block-count layer violates this bound for qubits. The
six- and eight-block layers also violate it at that size. We make no minimality claim
for the party count among all possible obstructions.
For any fixed upper bound on local dimension, empty
labels occur for all sufficiently large $n$. For
example the number of pair partitions on $2m$ sites
is $(2m-1)!!$, which eventually exceeds any fixed
exponential. One can add a distinguished singleton for
odd $n$. Take the ideal generated by this antichain.

\section{One ideal, one state}\label{sec:atom}

Fix a proper ideal $H\in\Lat_n$. Take $q\ge
\max_{\sigma\in\Max H}|\sigma|$ and local dimension $q$
at every site. For a word $w\in[q]^n$, write $\eqp(w)$ for
the partition into equal letters. Let $c_a=a\cdots a$,
$u=\sum_a\ket{c_a}$ and $C=\sum_a\proj{c_a}$. Define
\begin{equation}\label{eq:atom}
 X_H=\proj{u}
       +\sum_{\substack{w\ {\rm nonconstant}\\\eqp(w)\notin H}}\proj w,
 \qquad
 N_H=\tr X_H=\#\{w:\eqp(w)\notin H\}.
\end{equation}
This is a positive semidefinite integer matrix.
We work with unnormalized operators and write
$\widehat{\Spt}(L)$ for the cone over $\Spt(L)$.

\begin{theorem}\label{th:atom}
The exact profile of the state in \eqref{eq:atom} is
\[
        X_H/N_H\in\Spt(L)\quad\Longleftrightarrow\quad
                                L\not\subseteq H.
\]
In fact $X_H$ is separable on each individual partition
outside $H$. When $q=\max_{\sigma\in\Max H}|\sigma|$
and $h=|\Max H|$, the exact white-noise threshold is
\begin{equation}\label{eq:white}
 X_H+\epsilon I\in\widehat{\Spt}(H)
         \quad\Longleftrightarrow\quad
                 \epsilon\ge\frac{1}{q-2+h}\qquad(\epsilon\ge0).
\end{equation}
For unit-trace states mixed with $I/q^n$, the critical
white fraction is $q^n/(q^n+N_H(q-2+h))$.
\end{theorem}

\subsection{Product decompositions}
Given a nonempty set of colors $A\subseteq[q]$ and a
partition $\pi=\{B_1,\ldots,B_b\}$ form the unnormalized
block product
\[
         \bigotimes_{j=1}^b\ \sum_{a\in A}
               z_{ja}\,\ket a^{\otimes |B_j|},
 \qquad z_{ba}=\prod_{j<b}\overline{z_{ja}} .
\]
Tensor factors are placed back at their original sites.
Average its projector over independent uniform cube roots
of unity for $j<b$ and $a\in A$. Denote the result by
$Y(\pi,A)$. It has unit diagonal on the words using $A$
that are constant on each block of $\pi$, and zero diagonal
elsewhere. Its only off-diagonal entries join two distinct
constant words with colors in $A$, and they all equal one.

Indeed for a pair of block colorings $a_j,b_j$ the exponents
tested by the average are entries of
\[
                  e_{a_j}-e_{b_j}-e_{a_b}+e_{b_b}.
\]
Their absolute values are at most two. Vanishing modulo
three therefore forces the same difference vector on
every block. A zero difference gives a diagonal entry,
and a nonzero difference specifies the same ordered
pair of distinct colors on each block. The description
also holds for one block.

If $\pi\notin H$, every coarsening of $\pi$ is outside
$H$. Thus $X_H-Y(\pi,[q])$ is nonnegative diagonal and is
fully separable. This proves the positive direction.
For the negative direction consider any pure product on
a partition in $H$, grouped further to some $\sigma\in\Max H$.
If its vector lies in the range of $X_H$, its amplitudes
on constant words are all equal. Were the common amplitude
nonzero, every block would have nonzero amplitude on every
constant color. Give the blocks distinct colors. The word
thereby obtained has nonzero amplitude and equality
partition $\sigma$, although it is absent in
\eqref{eq:atom}. Hence all constants must vanish. Such
vectors alone cannot produce the constant diagonal of
$X_H$. This proves the profile assertion, including
exclusion of mixtures over all of $H$.

\subsection{A sparse observable and the sharp threshold}

For each $\sigma\in\Max H$ select one coloring of its
blocks by distinct colors and take its $q$ translates
under cyclic addition to all letters. Let $F$ be the
diagonal projector onto the resulting $qh$ words.
Different partitions give disjoint lists since $\eqp(w)$
recovers the partition. Put
\begin{equation}\label{eq:witness}
                   W_H=(q-1)C+F-\proj u .
\end{equation}
We prove that $W_H$ is nonnegative on $\Spt(H)$.
The scalar inequality needed is
\begin{equation}\label{eq:scalar}
 \left(\sum_{a=1}^q x_a\right)^2
 \le(q-1)\sum_{a=1}^q x_a^2+q\left(\prod_{a=1}^q x_a^2\right)^{1/q}
 \qquad(x_a\ge0).
\end{equation}
Here is a short proof. Put $S=\sum x_a$ and
$G=(\prod x_a^2)^{1/q}$. Maximize $S^2-qG$ on the
nonnegative unit sphere. On the boundary the result follows
by Cauchy--Schwarz. At an interior maximum the multiplier
$\gamma=S^2-qG$ satisfies
$\gamma x_a^2-Sx_a+G=0$ for every $a$. The equal case
gives $\gamma=q-1$. For two different positive roots $r,s$
of multiplicities $k,l$, one has
$\gamma=S/(r+s)=(kr+ls)/(r+s)\le q-1$. This proves
\eqref{eq:scalar}.

For a product grouped to $\sigma\in\Max H$, let $x_a$
be the absolute values of its constant-word amplitudes.
The product of the squared amplitudes on the $q$
translates chosen for $\sigma$ equals $\prod_a x_a^2$,
because each block receives each color once. By the
arithmetic--geometric mean inequality their sum is
at least $qG$. Now \eqref{eq:scalar} and the triangle
inequality give the claimed nonnegativity. In particular
\[
              \tr(W_H X_H)=-q,\qquad
              \tr W_H=q(q-2+h).
\]
This proves the lower bound in \eqref{eq:white}, valid
even for larger $q$.

For equality use a maximal $\sigma_0$ with $q$ blocks
and set $e=1/(q-2+h)$. Consider the sum
\begin{equation}\label{eq:repair}
  e\sum_{\sigma\in\Max H}Y(\sigma,[q])
      +e\sum_{a=1}^q Y(\sigma_0,[q]\setminus\{a\}).
\end{equation}
Each constant off-diagonal entry is $e(h+q-2)=1$ and
each constant diagonal entry is $1+e$. A nonconstant
word with equality partition in $H$ can occur only in
the first sum, and only if its partition is the very
maximal partition being used. In the second sum at most
$q-1$ colors occur, so the equality partition would be
strictly coarser than $\sigma_0$. Thus each such forbidden
word costs at most $e$. A nonconstant word outside $H$
costs at most $e(h+q-2)=1$ since at least two colors
are used. This leaves a nonnegative diagonal remainder
in $X_H+eI$. The construction includes $q=2$. Adding
further identity proves \eqref{eq:white}.

\begin{example}
For four parties take $H$ generated by all partitions
into three blocks. There are six maximal partitions,
$q=3$ suffices and $N_H=3+7\cdot6=45$. Each of the
seven bipartitions is individually separable. The state
lies outside even the convex hull of the three-block
classes. The exact white fraction for entering that hull
is $81/(81+7\cdot45)=9/44$.
\end{example}

For $H$ generated by bipartitions the construction
uses two colors. In this case the mixture test already
follows from the fixed-partition criterion of D\"ur and
Cirac \cite{DC} by projecting
each term and summing the resulting cones. It gives
the same threshold $1/h$. The construction here permits
maximal partitions with arbitrary block counts, including
cases that need the higher-color constraints. A related
companion draft \cite{Colors} studies the broader color-symmetric
section. The argument here is self-contained.

\section{Putting the states together}

\begin{proof}[Proof of Theorem~\ref{th:pos}]
If $r=0$ all tests are true and any fully separable
state suffices. Otherwise use the common color count
$q$ in the theorem. At each site allocate disjoint
coordinate subspaces of dimension $q$, indexed by local
classical labels. Condition \eqref{eq:space} permits
different label tuples for the $r$ maximal false ideals
$H$. Put a copy of $X_H$ in the corresponding tensor
product of subspaces and add these operators. Normalize
by the sum of their traces.

For $L\in U$ no false $H$ contains $L$. Each summand
therefore passes $L$ by Theorem~\ref{th:atom}, so the
sum passes. If $L\notin U$ choose a maximal false $H$
containing $L$. The product of the local projections
onto its label tuple selects $X_H$ alone. Local
projection preserves each cone $\widehat{\Spt}(L)$
because it takes every allowed product to another
such product or zero. Thus $L$ cannot hold. Equivalently
use the operator $W_H$ extended by zero outside that
tuple as a separating observable.

Finally the maximally mixed state $\Omega=I/D$ is
interior to full separability. For example at each site
take the projectors onto the standard basis vectors
and the unnormalized $e_i+\zeta e_j$ for $i<j$ and
$\zeta\in\{1,-1,i,-i\}$. These span the Hermitian space
and sum to a positive multiple of the identity. Tensor
the lists to obtain a spanning positive combination.
Mixing any member of any nonempty class slightly with
$\Omega$ therefore moves it into the interior of
every true test. All false tests remain false by
closedness and finiteness. Density of rational
Hermitian trace-one matrices gives the claim. This
also answers the nonzero-measure question raised
for nonempty classes in \cite[Sec.~VII]{S}, in the
ordinary affine volume sense. For the underlying
interior argument and its use on particular three-qubit
sets see \cite[Proposition~7.4]{HHK18} and \cite{HKS}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:joint}]
Use a classical tuple for \emph{each} proper ideal
$H\in\Lat_n$ and $q=n$ for every tuple. Equal local
dimensions $n\lceil(K_n-1)^{1/n}\rceil$ suffice.
For a label $U$ give each tuple weight $1/(K_n-1)$
and put on it
\[
       \begin{cases}
        X_H/N_H,& H\notin U,\\
        I/n^n,& H\in U.
       \end{cases}
\]
Use no mass on unused tuples. Denote this state by
$\sigma_U$. The same local projection proof shows
$\prof(\sigma_U)=U$. For example $L\notin U$ is
excluded by its own tuple $H=L$.

For $\Phi_V$, read all local labels, communicate the
tuple, and replace the local data by independent
maximally mixed data if the tuple names an ideal
in $V$. Otherwise keep the data unchanged. Leave unused
tuples unchanged after reading. Extra local dimensions,
if any, have their own labels. This is a unital
deterministic LOCC channel. The projections dephase the
tuple and the conditional resets are idempotent. Thus
the displayed composition identity holds on \emph{all}
operators. On the indicated states the channel
implements union of labels.

Use the same rational white fraction $\delta>0$ on
all states and put $\rho_U=(1-\delta)\sigma_U+\delta\Omega$.
The channel relations persist. For an explicit common
choice take
\[
 \delta=\frac{1}{2\big(1+(K_n-1)n^n(n-2+|\Pos_n|)\big)} .
\]
Indeed an extended $W_H$ on a false tuple reads
$-n/((K_n-1)N_H)$ before mixing, while on $\Omega$
it reads $n(n-2+|\Max H|)/D$. The new reading stays
strictly negative. All true tests become interior.
Conversely an LOCC channel preserves every set in
\eqref{eq:sets}. Hence it can only increase the true
label under inclusion.
\end{proof}

The same conclusions for a chosen subcollection of
tests containing $\Pos_n$ follow by taking upward
closures in $\Lat_n$ and restricting back. The
construction concerns general multipartite systems.
It imposes no collective-unitary symmetry on the
individual parties.

\subsection{An invariant realization on groups of qubits}

If the parties are allowed to be laboratories, with
operations inside each laboratory unrestricted, there
is also a common-unitary invariant realization. Encode
a local alphabet of size $d$ in $4\lceil\log_2 d\rceil$
qubits. For each four-qubit group the product of two
singlets on pairs $12,34$ and the product on pairs
$13,24$ are independent, since one has a nonzero
$0011$ coefficient and the other does not. Both
transform by the scalar $(\det U)^2$ under
$U^{\otimes4}$. An orthonormal basis of their span
therefore encodes one qubit. Tensoring and restricting
to $d$ coordinates gives a local isometry. Apply
these isometries to all parties. The encoded density
matrix is a Werner state of the physical qubits,
invariant under every common $U\in U(2)$. Isometries
preserve every test on partitions of laboratories,
and local compression by their adjoints proves the
converse. The channels on the encoded subspaces are
also local to laboratories after communication.
This observation does not give the same classification
for partitions splitting a laboratory into its
physical qubits.

\section{How much dimension does universality require?}

We give a self-contained counting argument. The underlying
methods are the critical point method, Hermite trace forms
and bounds on polynomial sign conditions. We give the
degree estimates because the number of convex membership
tests grows much faster than the number of parties.

\begin{lemma}\label{le:sign}
The number of sign lists, including zeros, attained by $s$
real polynomials of degree at most $p$ in $a$ variables
is at most $(4sp+1)^a$ for integers $s,p\ge1$.
\end{lemma}
\begin{proof}
Choose one representative of each attained list. Take
$\eta>0$ smaller than every nonzero absolute reading on
these finitely many points, choosing any positive $\eta$
if there are none. The two signs for $f\pm\eta$ now
distinguish the three original signs. Write $Q$ for
the product of all $2s$ shifted polynomials. The chosen
points lie in different connected components of
$\{Q\ne0\}$. For small enough $t>0$,
\[
                    Q(x)^2-t\sum_i x_i^{4sp+2}
\]
is positive at each chosen point, is nonpositive on
the boundary of its component and tends to minus infinity
at infinity. Hence each such component contains a critical
point. The gradient equations express each $x_i^{4sp+1}$
through terms of lower total degree. Their quotient
algebra has dimension at most $(4sp+1)^a$ by monomial
reduction. Any finite set of distinct common zeros gives
at least as many independent evaluations by polynomial
interpolation. This bounds the number of chosen points.
\end{proof}

\begin{lemma}\label{le:zero}
Let $F(y,z)$ be a nonnegative real polynomial of degree
at most an integer $p\ge2$ in parameters $y$ and $k\ge1$ real
unknowns $z$. Suppose $F(y,z)$ tends to infinity with
$\norm z$ for each fixed $y$. The existence of a real
zero in $z$ is determined by signs of at most
$p^{O(k)}$ polynomials in $y$ of degrees $p^{O(k)}$,
with absolute constants.
\end{lemma}
\begin{proof}
For $t>0$ use the critical points of
\[
                F(y,z)+t^2\sum_i z_i^{2p}.
\]
There is a real zero of $F$ if and only if for all
sufficiently small positive $t$ some real critical
point has $F<t$. Indeed a zero bounds the perturbed
minimum by a constant times $t^2$. In its absence the
unperturbed minimum is positive by the growth condition.

For fixed $y,t$ the gradient equations solve for
$z_i^{2p-1}$ by polynomials of lower degree with
denominator $2pt^2$. The monomials with individual
exponents less than $2p-1$ give a basis of the quotient
algebra of dimension $b=(2p-1)^k$. For clarity the
reduction terminates by total degree and is unique.
If two different powers can be replaced, doing both
on their original disjoint factors gives the same
polynomial in either order. Induction on degree then
makes all complete reductions agree. Thus all multiples
of the equations have zero remainder, proving independence.

For $g=t-F$ and $g=(t-F)^2$ form the real symmetric
matrices of the bilinear forms on this algebra
\[
          (a_1,a_2)\longmapsto
             \trn(\text{multiplication by }g a_1 a_2).
\]
Their signatures equal the sums of $\sgn(g)$ over
the distinct real critical points. Here is the trace
argument, including multiple roots. Over $\CC$ the
commuting multiplication matrices are simultaneously
upper triangular, by successive common eigenvectors
on invariant quotients. Their diagonal characters
evaluate at common zeros, since the equations vanish
in the algebra. Every such zero occurs, as evaluation
there is a common left eigenvector and one may take a
linear combination distinguishing the finite set of
points. Thus the trace form factors through evaluation
with positive integer multiplicities. Interpolation
allows arbitrary values at the points subject to conjugacy
for real polynomials. Each nonreal conjugate pair has
zero signature, since the form on that pair is a real
part of a complex multiple of a product. The real
points contribute one sign each. The sum of the two
signatures is twice the number of real points with
$F<t$.

To track degrees, the products for a matrix entry,
including a basis vector for the multiplication trace,
have degree $O(kp)$ in $z$. Each reduction branch
takes $O(kp)$ steps. Clear a common positive power
of $2pt^2$ from the denominators. The resulting
entries have degree $O(kp^2)$ in $(y,t)$. For each
resulting matrix $A$, take the leading principal
minors of $\pm A+uI$ as polynomials in $u$.
Their signs for sufficiently small $u>0$ determine
both inertia counts of $A$, by successive symmetric
pivots, since the shifted minors are monic and zero
eigenvalues shift positively. The coefficient
polynomials in $(y,t)$ have degree $O(bkp^2)$.
For fixed $t$, use the first nonvanishing coefficient
in increasing powers of $u$. For eventual behavior
as $t$ decreases to zero do the same in increasing
powers of $t$ in each coefficient. Identically zero
coefficients are recognized by zero signs. The resulting
number of signs and the degrees are polynomial in
$b,k,p$, hence $p^{O(k)}$ as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:size}]
Put $B=|\Pos_n|$, $K=K_n$.
Partition the $K$ ideals into at most $B$ layers by
cardinality. A largest layer has at least $K/B$ members
and is an antichain. Its nonempty subfamilies generate
distinct up-sets. Thus any universal system must realize
at least $2^{K/B}-1$ labels.

Conversely apply the rank argument to every test.
Enumerate lists of $D^2$ partitions, allowing repetitions
and zero weights. There are at most $B^{D^2}$ lists.
For each list, membership using it is described by a
polynomial zero test. Write a normalized block vector
for every block of each entry. Write the weights as
squares of real numbers $r_j$ with $\sum r_j^2=1$.
Use the sum of squares of all normalization residuals
and the squared Frobenius norm of the difference
between the reconstructed mixture and the input
Hermitian matrix. This polynomial is coercive in all
unknowns for fixed input because of the normalization
residuals. Its degree is $O(n)$. The sum of the block
dimensions for a partition is at most $D$, since
$a+b\le ab$ for integers $a,b\ge2$. There are therefore
$O(D^3)$ real unknowns and $D^2$ real input parameters.

By Lemma~\ref{le:zero}, signs of at most
$B^{D^2}n^{O(D^3)}$ polynomials of degrees
$n^{O(D^3)}$ suffice for all lists. The full profile
follows, since an ideal passes if and only if it
contains a successful list. Lemma~\ref{le:sign}
bounds the logarithm of the number of profiles by
\[
       O(D^4\log B+D^5\log n)=O(D^5\log n),
\]
using $B\le n^n$ and $D\ge2^n$.
Thus $D^5\log n$ is at least a constant times $K/B$
for large $n$. The partition poset itself has a layer
of size at least $B/n$, so $K\ge2^{B/n}-1$. Since
already $B\ge2^{n-1}$, we have
$\log(B\log n)=o(\log K)$. This proves the lower
bound for $D_n$. The total dimension in
Theorem~\ref{th:joint} is at most $(2n)^nK=K^{1+o(1)}$,
proving the upper bounds.

For equal local dimensions we can reduce the cost
of the zero test. Keep only partitions whose blocks
have size at most $t=\lceil 3n\log\log n/\log n\rceil$,
for $n$ sufficiently large. The number $b$ of removed
partitions is at most $2^n n^{n-t}$, by specifying
a large block and a partition of the remaining sites.
For $m=\lfloor n/\log n\rfloor$ there are at least
$m^{n-m}$ partitions formed by attaching each of the
last $n-m$ parties to one of $m$ separate anchors.
Consequently $b=o(B/n)$ by taking logarithms.
Intersection with the retained down-set is nonempty
and loses at most $b$ bits of information per ideal,
so there are at least $K/2^b=K^{1-o(1)}$ retained
ideals. These are themselves full-system ideals.
Use their largest cardinality layer to give the lower
bound on profile counts, taking full upward closures
of its subfamilies. The lower bound on the logarithm
is now $K^{1-o(1)}$.

In the list count for these tests, every block has
dimension at most $D^{t/n}=D^{o(1)}$. The unknowns
therefore number at most $D^{2+o(1)}$, including all
block coordinates and weights. Inserting this in the
two lemmas gives an upper bound of $D^{4+o(1)}$
for the logarithm of the restricted profile count.
Here $n\le\log_2 D$. This gives the equal-dimension
lower bound.

Finally take a chain of $K$ nonempty up-sets by adding
the tests in reverse linear extension order.
The adjoint channels $\Phi_V^*$ are unital completely
positive projections by the composition law. Their ranges
are their fixed spaces. For $V\subsetneq W$ the
range of $\Phi_W^*$ lies strictly inside that of
$\Phi_V^*$. Indeed equality, together with the two
ordered composition identities, would give equal
channels. Yet $\Phi_V$ fixes $\rho_V$ whereas
$\Phi_W$ sends it to $\rho_W$ of a different class.

Each range is a unital $*$-subalgebra. In fact the
faithful state $\rho_{\Lat_n}$ is fixed by all
$\Phi_V$. For $X$ in the adjoint fixed space, the
Schwarz inequality gives $\Phi_V^*(X^*X)\ge X^*X$,
as follows by applying complete positivity to the
two-by-two block matrix with block rows
$(X^*X,X^*)$ and $(X,I)$. The faithful state gives
zero reading on the difference, forcing equality.
Polarization and preservation of adjoints give the
algebra assertion.

A strict chain of unital $*$-subalgebras of $M_D$
has at most $2D-1$ members \cite[Lemma~3.5]{JR}.
To recall the count, a direct sum of matrix algebras
of sizes $a_i$ has height $\sum_i(2a_i-1)$.
Under a unital inclusion into one with sizes $b_j$
the multiplicities $c_{ji}$ satisfy $b_j=\sum_i c_{ji}a_i$
with no zero row or column, by the finite-dimensional
$*$-algebra decomposition. The height gain is
\[
  2\sum_i a_i\big(\sum_j c_{ji}-1\big)+\# i-\# j
             \ \ge\ 2\sum_{ij}c_{ji}-\# i-\# j\ge0 ,
\]
where $\# i,\# j$ count simple summands. Equality requires
a permutation multiplicity matrix and hence equal
algebras by dimension. Thus $K\le2D-1$.
This last inequality uses the joint channel law
and a faithful common fixed state. It need not hold
by the same argument for weak conversions witnessed
by different representatives.
\end{proof}

\section{Small systems and scope}

For three parties the full classification has twenty
labels. Han and Kye \cite{HK} showed that all twenty
are attained already on three qubits. Our sufficient
dimensions can be much larger than necessary. The
distinction between the two questions is visible even
here. Existence of one state for each label does not
prescribe conversions of an arbitrary supplied state.

For four parties the fifteen partitions give $346$
nonempty ideals. The proper nonempty ideals have width
$45$. These finite counts have short certificates in
the accompanying code. One enumerates down-sets by
bit masks, exhibits $45$ incomparable members, and
covers all $345$ proper ideals by $45$ chains.
Thus $r\le45$. Unless the only maximal false ideal
consists of the singleton partition, every maximal
partition of a maximal false ideal has at most three
blocks. Indeed that exceptional ideal is comparable
with every nonempty ideal. Therefore $d_i=9$ suffices
for every label individually by \eqref{eq:space},
using $3^4\ge45$ and treating the exception with $q=4$.

The tests here use the full level-II lattice and the
level-III labels in \cite[Eqs.~(43)--(46)]{S}. The restriction
to one partition at a time is related to the separability
polytopes of \cite{Z}. The corresponding question for
statistical correlation \cite{SC} uses different state
sets. Lattices obtained by iterating intersections and
convex hulls \cite{HKS,HHK} have additional tests that
are outside our quantifiers. For more general sign
condition estimates see \cite{BPR}. No minimality
of the sufficient dimensions for a given label is
assumed.

\subsection*{Verification materials}
The accompanying Lean sources cover the rank obstruction, the
seventeen-qubit example, realization with growing dimensions,
interior points and the simultaneous family with its explicit
finite local protocol. The positive conversion statement concerns
chosen representatives. The dimension asymptotics in
Theorem~\ref{th:size} rely on the written proof. The supplement
includes exact finite checks and replay instructions.

\end{document}